\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\pdftrailerid{}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[title]{appendix}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\hypersetup{
  pdftitle={Stump's conjecture on determinantal diagonal coinvariants fails for G4 and H3},
  pdfauthor={Peter Graham},
  pdfsubject={Counterexamples to Stump's Fuss-Catalan conjecture for diagonal coinvariants},
  pdfkeywords={diagonal coinvariants, complex reflection groups, Fuss-Catalan numbers, G4, H3, rational Cherednik algebra}
}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}{Corollary}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\DR}{\mathrm{DR}}
\newcommand{\Cat}{\mathrm{Cat}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\tr}{\operatorname{tr}}

\title{Stump's conjecture on determinantal diagonal coinvariants fails for $G_4$ and $H_3$}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 17, 2026}

\begin{document}
\maketitle

\begin{abstract}
Stump conjectured that the determinant-isotypic component of the generalized diagonal coinvariants of a well-generated complex reflection group $W$ has dimension $\Cat^{(m)}(W)$ and $q$-Fuss--Catalan shifted specialization, extending Haiman's theorem for symmetric groups. We show both conjectures fail for $G_4$ at $m = 1$, where the dimension is $6$ rather than $5$, and compute its exact bigraded Hilbert series; its $q^4$-shifted specialization is not palindromic. Both also fail for the real icosahedral group $H_3$ at $m = 2$, where we exhibit a $145$-dimensional submodule against $\Cat^{(2)}(H_3) = 143$ with excess $q^{28} + q^{32}$. Assuming Stump's rational Cherednik surjection and character theorems for $H_3$ at $m = 2$, this submodule forces at least two trivial summands into the kernel, refuting his conjecture that the kernel contains no trivial representation. The Reynolds reductions and explicit $G_4$ result are checked in Lean~4; the $H_3$ computations are checked by exact-arithmetic programs.

This work has not yet been reviewed by experts. The proofs, Lean formalization, computations, code and text were produced by AI models from OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}


\section{Introduction}

For the symmetric group $\mathfrak{S}_n$, Haiman conjectured~\cite{Haiman1994} and proved via the Hilbert scheme of points $\operatorname{Hilb}^n(\C^2)$~\cite{Haiman2002} that the alternating component of the diagonal coinvariant ring has dimension equal to the Catalan number $\frac{1}{n+1}\binom{2n}{n}$. Stump~\cite{Stump2010} generalized diagonal coinvariants to every finite complex reflection group $W$ and every Fuss parameter $m \ge 1$, and conjectured that the determinant-isotypic component always has Fuss--Catalan dimension and shifted $q,q^{-1}$-specialization equal to the $q$-Fuss--Catalan polynomial (and hence palindromic).

Let $W \subset \GL(V)$ be an irreducible finite complex reflection group of rank $\ell = \dim_\C V$. By the Shephard--Todd--Chevalley theorem~\cite{ShephardTodd,Chevalley}, $\Sym(V^*)^W$ is a polynomial ring on homogeneous generators of uniquely determined degrees $d_1 \le \cdots \le d_\ell$. Call $W$ \emph{well-generated} if it is generated by $\ell$ reflections; then $h = d_\ell$ is its Coxeter number, $N = \sum_{i=1}^\ell (d_i - 1)$ is its number of reflections, and $N^* = \sum_{i=1}^\ell (d_i^* + 1)$ is its number of reflecting hyperplanes (with codegrees $d_i^* = h - d_{\ell+1-i}$). For $m \ge 1$, the $W$-Fuss--Catalan number is $\Cat^{(m)}(W) := \prod_{i=1}^\ell (d_i + mh)/d_i$, with $q$-analogue $\prod_{i=1}^\ell [d_i + mh]_q / [d_i]_q$ (where $[n]_q = 1 + q + \cdots + q^{n-1}$); Bessis~\cite{Bessis} and Bessis and Reiner~\cite{BessisReiner} studied both via noncrossing partitions. We call $W$ \emph{real} when it is conjugate into $\GL_\ell(\R)$ (that is, a finite Coxeter group).

Let $W$ act diagonally on the polynomial ring $R := \Sym(V^* \oplus V) = \C[\mathbf{x}, \mathbf{y}]$, with $\mathbf{x}$ transforming by ${}^t g^{-1}$ and $\mathbf{y}$ by $g$. Write $\varepsilon = \det$ on $V$, $e = \frac{1}{|W|}\sum_{g \in W} g$, $e_\varepsilon = \frac{1}{|W|}\sum_{g \in W} \det(g)^{-1} g$, $B = R^W$, $B_+$ for the positive-degree ideal of~$B$, $\mathcal{I} = R B_+$, $D = e_\varepsilon R$ (the polynomials on which $W$ acts by $\det$), and $\mathcal{A} = R D$. For $m \ge 1$, Stump~\cite[Sections~3.1--3.3 and~4.2]{Stump2010} defined the generalized diagonal coinvariants, their $\varepsilon$-isotypic (determinantal) component, and its bigraded Hilbert series by
\[
  \DR^{(m)}(W) := \bigl(\mathcal{A}^{m-1} / \mathcal{A}^{m-1}\mathcal{I}\bigr) \otimes \varepsilon^{\otimes(1-m)}, \qquad
  M^{(m)}(W) := e_\varepsilon \DR^{(m)}(W),
\]
and $\Cat^{(m)}(W; q, t) := \sum_{a,b \ge 0} \dim M^{(m)}(W)_{a,b}\, q^a t^b$. For a finite real reflection group $W$, let $L^{(m)}$ denote the finite-dimensional simple module $L(\mathrm{triv})$ of the rational Cherednik algebra of $W$ at parameter $c = m + 1/h$~\cite{BEG2003}, and let $\gr(L^{(m)})$ be its associated graded module for the filtration of Stump~\cite[\S4.2.1]{Stump2010}. Stump's Theorem~10~\cite{Stump2010} asserts a natural bigraded $W$-module surjection $\pi : \DR^{(m)}(W) \otimes \varepsilon \twoheadrightarrow \gr(L^{(m)})$, and Stump's Theorem~9 and~\S4.2.1 (citing Berest--Etingof--Ginzburg~\cite[Theorems~1.4(i) and~1.10(iii)]{BEG2003}) give the $(a-b)$-graded Hilbert series of its $W$-invariant subspace $e\gr(L^{(m)})$ as $q^{-mN}\prod_{i=1}^\ell [d_i + mh]_q / [d_i]_q$. We refer to the existence of this bigraded $W$-equivariant surjection $\pi$ together with this $(a-b)$-graded trivial image series as \emph{Hypothesis~\textup{(H)}} for $(W, m)$.

Stump~\cite{Stump2010} conjectured for every well-generated complex reflection group $W$ and every $m \ge 1$:
\begin{itemize}\setlength{\itemsep}{2pt}
  \item \emph{Conjecture~2}~\cite[Conjecture~2]{Stump2010} (see also~\cite[Conjecture~3.10]{Stump2008}): $\dim M^{(m)}(W) = \Cat^{(m)}(W)$.
  \item \emph{Conjecture~3}~\cite[Conjecture~3]{Stump2010} (one shift in~\cite[Conjecture~3.11]{Stump2008}): the specializations at $t = q^{-1}$ and $q \leftrightarrow t$ satisfy\footnote{Stump's displayed formula swaps the two shifts, writing $q^{mN}\Cat^{(m)}(W; q, q^{-1}) = q^{mN^*}\Cat^{(m)}(W; q^{-1}, q)$; for real $W$ they agree since $N = N^*$, our shifts match Stump's Section~3.1 action and Table~4 for $G(3,1,2)$, and $G_4$ violates both readings.}
  \[
    q^{mN^*} \Cat^{(m)}(W; q, q^{-1}) = q^{mN} \Cat^{(m)}(W; q^{-1}, q) = \prod_{i=1}^\ell \frac{[d_i + mh]_q}{[d_i]_q}.
  \]
  \item \emph{Conjecture~5} (stated by Stump~\cite{Stump2010} as Conjecture~5 (M.~Haiman)): for every finite real reflection group $W$, the kernel of $\pi : \DR^{(m)}(W) \otimes \varepsilon \twoheadrightarrow \gr(L^{(m)})$ contains no copy of the trivial representation.
\end{itemize}
Because $\prod_{i=1}^\ell [d_i + mh]_q / [d_i]_q$ is palindromic (its sequence of coefficients reads the same forward and backward), Conjecture~3 predicts palindromy of $q^{mN^*}\Cat^{(m)}(W; q, q^{-1})$.

Much positive evidence had accumulated. Gordon~\cite{Gordon2003} constructed an $(h+1)^\ell$-dimensional graded $W$-stable quotient of $\DR^{(1)}(W)$ for Weyl groups from a simple rational Cherednik module. For other real reflection groups at $m = 1$, Haiman~\cite[Conjecture~7.2.5]{HaimanCDM} conjectured a quotient by the largest ideal avoiding the sign component (reporting it true for $\mathfrak{S}_n$, provable for $B_n$, and checked for $D_4$), and proved~\cite[Proposition~7.2.6]{HaimanCDM} that this conjecture would identify that quotient with Gordon's. Gordon and Griffeth~\cite{GordonGriffeth} constructed $q,t$-Catalan polynomials for all complex reflection groups via rational Cherednik algebras (for well-generated~$W$, their $q = t = 1$ specialization equals $\Cat^{(1)}(W)$, hence $5$ for $G_4$) and expected them to agree with Stump's~\cite[\S1.7]{GordonGriffeth}; by Theorem~\ref{thm:main}(a) below, the two differ for $G_4$. Stump~\cite{Stump2010} proved Conjectures~2 and~3 for dihedral and cyclic groups, and Oblomkov~\cite[Theorem~9.4]{Oblomkov2026} proved Conjectures~2, 3, and~5 for $W = B_n$ and all sufficiently large~$m$ (using Stump's Theorem~10 surjection as a proved input in~\cite[Theorem~9.1]{Oblomkov2026}). At $m = 1$, Griffeth~\cite[Theorem~1.1 and~\S1E]{Griffeth2023} constructed a $(g+1)^\ell$-dimensional Cherednik quotient ($g = 2N/\ell$) giving $\dim M^{(1)}(W) \ge \Cat^{(1)}(W)$ for $G(r,1,n)$ and for primitive complex reflection groups with reflections of order greater than~$2$, which for $G_4$ gives at least~$5$. For real groups at $m = 1$, the multiplicity remains open beyond the proved cases; Jiang and Lentfer~\cite{JiangLentfer2026} list type~$B_n$ as conjectural, established only as a lower bound. Stump's tables~\cite{Stump2010} did not include $G_4$ at $m = 1$ or $H_3$ at $m = 2$ (his earlier extended abstract~\cite[Remark~3.9]{Stump2008} notes computer checks including $H_3$ for small~$m$ without specifying the range of~$m$), and Griffeth's bound gives only a lower bound; those are the two cases in which we refute the conjectures below.

We show that Conjectures~2 and~3 fail for the exceptional complex reflection group $G_4$ at $m = 1$ and for the real icosahedral group $H_3$ at $m = 2$, and that under Hypothesis~(H) Conjecture~5 also fails for $H_3$ at $m = 2$.

\begin{theorem}\label{thm:main}
Let $M^{(m)}(W) = e_\varepsilon \DR^{(m)}(W)$ and $\Cat^{(m)}(W; q, t)$ be as defined above.
\begin{enumerate}
  \item[\textup{(a)}] For the irreducible well-generated rank-two complex reflection group $G_4 := \langle g_1, g_2 \rangle \subset \GL_2(\C)$ of~\eqref{eq:g4-gens} at $m = 1$ \textup{(}order $24$, degrees $4, 6$, $h = 6$, $N = 8$, $N^* = 4$, $\Cat^{(1)}(G_4) = 5$\textup{)},
  \[
    \dim M^{(1)}(G_4) = 6, \qquad \Cat^{(1)}(G_4; q, t) = t^4 + q^2 t^2 + q^2 t^4 + q^3 t + q^5 t + q^8,
  \]
  and the shifted specializations satisfy
  \[
    q^4 \Cat^{(1)}(G_4; q, q^{-1}) = \frac{[10]_q [12]_q}{[4]_q [6]_q} + q^2, \qquad
    q^8 \Cat^{(1)}(G_4; q^{-1}, q) = \frac{[10]_q [12]_q}{[4]_q [6]_q} + q^{10}.
  \]
  In particular, $q^4 \Cat^{(1)}(G_4; q, q^{-1})$ is not palindromic, and Conjectures~2 and~3 fail for $G_4$ at $m = 1$.

  \item[\textup{(b)}] For the real icosahedral reflection group $H_3$ at $m = 2$ \textup{(}order $120$, degrees $2, 6, 10$, $h = 10$, $N = N^* = 15$, $\Cat^{(2)}(H_3) = 143$\textup{)}, $M^{(2)}(H_3)$ contains an explicit $145$-dimensional $\SL_2(\C)$-submodule, so $\dim M^{(2)}(H_3) \ge 145 > 143$ and, coefficientwise in~$q$,
  \[
    q^{30} \Cat^{(2)}(H_3; q, q^{-1}) \ge \frac{[22]_q [26]_q [30]_q}{[2]_q [6]_q [10]_q} + q^{28} + q^{32}.
  \]
  In particular, Conjectures~2 and~3 fail for the real group $H_3$ at $m = 2$.

  \item[\textup{(c)}] Under Hypothesis~\textup{(H)} for $(H_3, 2)$, the kernel of the surjection $\pi : \DR^{(2)}(H_3) \otimes \varepsilon \twoheadrightarrow \gr(L^{(2)})$ contains at least two copies of the trivial representation, at least one in each difference degree $a - b = \pm 2$, refuting Conjecture~5 at $m = 2$. In particular, assuming the $(a-b)$-graded trivial image character formula of Hypothesis~\textup{(H)}, Stump's Theorem~10 \textup{(}as stated\textup{)} and Conjecture~5 cannot both hold for $(H_3, 2)$, since any such bigraded surjection has trivial kernel summands in difference degrees $a - b = \pm 2$.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:main} is exact for $G_4$ at $m = 1$ (sharpening Griffeth's lower bound of~$5$) and gives a lower bound only for $H_3$ at $m = 2$; parts~(a) and~(b) use no rational Cherednik algebra theory. These examples leave Haiman's type~$A$ theorems, Haiman's real $m = 1$ Conjecture~7.2.5, and the crystallographic Weyl-group cases of Stump's conjectures untouched.

\paragraph{Idea of the proofs.}
After Reynolds averaging identifies $M^{(1)}(W) \cong D / B_+ D$ and, for real~$W$, $M^{(2)}(W) \cong (D^2 / B_+ D^2) \otimes \varepsilon$ (Section~\ref{sec:reduction}), the two counterexamples use completely different mechanisms.

For $G_4$ at $m = 1$ (Section~\ref{sec:g4}), character inner products over $\Z[\zeta]$ ($\zeta = e^{2\pi i/3}$) show that six bidegrees in $\{0,\dots,8\}^2$ have $\dim D_{a,b} = 1$ and cannot be reached by multiplying lower-degree elements of $D$ by positive-degree invariants in $B_+$, so all six classes survive in $D / B_+ D$. The four pure invariants of degrees $4$ and~$6$ form a regular sequence cutting off all bidegrees with $a \ge 9$ or $b \ge 9$, and exact linear algebra eliminates the remaining $75$ bidegrees in $\{0,\dots,8\}^2$.

For $H_3$ at $m = 2$ (Section~\ref{sec:h3}), central inversion splits rotation invariants into $B$ and $D$ by total-degree parity, and the $\SL_2(\C)$ action mixing $\mathbf{x}$ and $\mathbf{y}$ commutes with $H_3$. That symmetry turns exact evaluation-rank lower bounds in just nine bidegrees into whole $\SL_2(\C)$-strings totaling $145$ dimensions, realized explicitly by nine classical Gordan--Cayley transvectants (highest-weight vectors built from polarized icosahedral invariants) of pairwise distinct weights. Section~\ref{sec:verify} summarizes the Lean~4 and exact-arithmetic verification and gives reproduction commands.

\section{Reynolds reduction}\label{sec:reduction}

\begin{lemma}\label{lem:reynolds}
Let $W \subset \GL(V)$ be a finite complex reflection group acting diagonally on $R = \Sym(V^* \oplus V)$, with $B = R^W$, $B_+ = \bigoplus_{a+b>0} B_{a,b}$, $\mathcal{I} = R B_+$, $D = e_\varepsilon R$, and $\mathcal{A} = R D$.
\begin{enumerate}
  \item[\textup{(a)}] As bigraded $W$-modules, $M^{(1)}(W) = e_\varepsilon(R/\mathcal{I}) \cong D / B_+ D$.
  \item[\textup{(b)}] If $W$ is a finite real reflection group \textup{(}so $\varepsilon = \varepsilon^{-1}$ and $\varepsilon^{\otimes 2}$ is trivial\textup{)}, then
  \[
    M^{(2)}(W) = e_\varepsilon\bigl((\mathcal{A} / \mathcal{A}\mathcal{I}) \otimes \varepsilon\bigr) \cong (D^2 / B_+ D^2) \otimes \varepsilon,
  \]
  where $D^2 = \operatorname{span}_\C\{\alpha\beta : \alpha,\beta \in D\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
In characteristic zero, $e$ and $e_\varepsilon$ are exact $B$-linear idempotent projectors preserving bidegree.

For~(a), exactness yields $e_\varepsilon(R/\mathcal{I}) \cong D / e_\varepsilon(R B_+)$. For any sum $\sum_k p_k f_k \in R B_+$ with $p_k \in R$ and $f_k \in B_+$, $B$-linearity gives $e_\varepsilon(\sum_k p_k f_k) = \sum_k e_\varepsilon(p_k) f_k \in B_+ D$, and conversely $B_+ D \subseteq e_\varepsilon(\mathcal{I})$.

For~(b), since $\varepsilon^{\otimes 2}$ is trivial, $e_\varepsilon((\mathcal{A}/\mathcal{A}\mathcal{I}) \otimes \varepsilon) = (\mathcal{A}/\mathcal{A}\mathcal{I})^W \otimes \varepsilon \cong (\mathcal{A}^W / (\mathcal{A}\mathcal{I})^W) \otimes \varepsilon$. Every element of $\mathcal{A} = R D$ is a sum $\sum_k p_k \alpha_k$ ($p_k \in R$, $\alpha_k \in D$). Since $D = e_\varepsilon R$ is the $\varepsilon$-isotypic component, $g(\alpha_k) = \varepsilon(g)\alpha_k$; because $W$ is real, $\varepsilon(g) = \varepsilon(g)^{-1}$, so
\[
  e(p_k \alpha_k) = \frac{1}{|W|}\sum_{g \in W} g(p_k)\varepsilon(g)^{-1}\alpha_k = e_\varepsilon(p_k)\alpha_k \in D^2,
\]
whence $\mathcal{A}^W = D^2$. Since $\mathcal{A}\mathcal{I} = B_+ \mathcal{A}$, $B$-linearity of $e$ gives $(\mathcal{A}\mathcal{I})^W = B_+ e(\mathcal{A}) = B_+ D^2$.
\end{proof}

\section{The group \texorpdfstring{$G_4$}{G4} at \texorpdfstring{$m = 1$}{m = 1}}\label{sec:g4}

Let $\zeta = e^{2\pi i/3}$ ($\zeta^2 + \zeta + 1 = 0$), and let $W \subset \GL_2(\C)$ be generated by
\begin{equation}\label{eq:g4-gens}
  g_1 = \begin{pmatrix} \zeta & 1 \\ 0 & 1 \end{pmatrix}, \qquad
  g_2 = \begin{pmatrix} 1 & 0 \\ -\zeta & \zeta \end{pmatrix}.
\end{equation}
Each generator has trace $1 + \zeta$ and determinant $\zeta$, hence spectrum $\{1, \zeta\}$ and order~$3$, so $g_1$ and $g_2$ are complex reflections. Exact closure over $\Z[\zeta]$ gives a finite group of order~$24$ satisfying $g_1 g_2 g_1 = g_2 g_1 g_2$ and $\det(g_1 g_2 - g_2 g_1) \neq 0$. Because $W$ is finite, it is completely reducible; a reducible rank-two group would be diagonalizable and hence abelian, contradicting $g_1 g_2 \neq g_2 g_1$. Thus $W$ is an irreducible well-generated rank-two complex reflection group.

For $g \in W$, expanding $\det(1 - X g)^{-1}$ shows that $c_k(g) = \tr_{\Sym^k(V)}(g)$ satisfies $c_0(g) = 1$, $c_1(g) = \tr(g)$, and $c_k(g) = \tr(g) c_{k-1}(g) - \det(g) c_{k-2}(g)$ ($k \ge 2$). Since eigenvalues of finite-order matrices are roots of unity, $\Sym^a(V^*)$ has character $\overline{c_a(g)}$, and the bidegree-$(a,b)$ dimensions $\beta(a,b) := \dim B_{a,b}$ and $\delta(a,b) := \dim D_{a,b}$ are
\begin{equation}\label{eq:g4-chars}
  \beta(a,b) = \frac{1}{|W|}\sum_{g \in W} \overline{c_a(g)}\, c_b(g), \qquad
  \delta(a,b) = \frac{1}{|W|}\sum_{g \in W} \overline{\det(g)}\,\overline{c_a(g)}\, c_b(g).
\end{equation}
Evaluating~\eqref{eq:g4-chars} over $\Z[\zeta]$ gives $(\beta(a,0))_{a=0}^6 = (1, 0, 0, 0, 1, 0, 1)$. By the Shephard--Todd--Chevalley theorem, $\Sym(V^*)^W$ has two polynomial generators; the first positive term forces $d_1 = 4$, and since $4 \nmid 6$, the next forces $d_2 = 6$. Thus $h = 6$, $N = 8$, $N^* = 4$, and $\Cat^{(1)}(G_4) = (10 \cdot 12)/(4 \cdot 6) = 5$. Proposition~\ref{prop:g4-id} (Appendix~\ref{app:details}) checks in writing that the order-three reflections identify $W$ uniquely as Shephard--Todd's~$G_4$, though the disproof uses only the explicit group~$W$.

\begin{proposition}\label{prop:g4}
Let $\mathcal{W} = \{(0,4), (2,2), (2,4), (3,1), (5,1), (8,0)\}$. For $W = G_4$,
\[
  \dim M^{(1)}(G_4)_{a,b} =
  \begin{cases}
    1 & \text{if } (a,b) \in \mathcal{W}, \\
    0 & \text{otherwise.}
  \end{cases}
\]
\end{proposition}

\begin{proof}
We combine a lower bound, a degree cutoff, and a matching upper bound.

\emph{Lower bound.} By Lemma~\ref{lem:reynolds}(a), $M^{(1)}(G_4)_{a,b} \cong D_{a,b} / (B_+ D)_{a,b}$, where $(B_+ D)_{a,b}$ is spanned by products $B_{i,j} D_{a-i,b-j}$ ($i + j > 0$). Evaluating~\eqref{eq:g4-chars} over $\Z[\zeta]$ shows that every $(a,b) \in \mathcal{W}$ (Table~\ref{tab:g4}) satisfies
\[
  \delta(a,b) = 1, \qquad \beta(i,j)\, \delta(a-i, b-j) = 0 \quad (0 \le i \le a,\ 0 \le j \le b,\ i+j > 0).
\]
Hence $(B_+ D)_{a,b} = 0$ and $\dim M^{(1)}(G_4)_{a,b} = 1$ for every $(a,b) \in \mathcal{W}$.

\emph{Bidegree cutoff.} Since $\Sym(V^*)^W$ and $\Sym(V)^W$ are each polynomial rings on generators of degrees $4$ and~$6$, those four pure-variable invariants form a homogeneous regular sequence in $R$. The quotient of $R$ by them has bigraded Hilbert series $[4]_q [6]_q [4]_t [6]_t$, supported in $\{0,\dots,8\}^2$. Because this quotient surjects onto $\DR^{(1)}(G_4)$, $M^{(1)}(G_4)_{a,b} = 0$ whenever $a \ge 9$ or $b \ge 9$.

\emph{Upper bound on $\{0,\dots,8\}^2$.} For fixed linear forms $\lambda_x \in V^*$ and $\lambda_y \in V$, the orbit sums $\sum_{g\in W} (g \cdot \lambda_x)^i (g \cdot \lambda_y)^j \in B_{i,j}$ and $\sum_{g\in W} \det(g)^{-1} (g \cdot \lambda_x)^{a-i} (g \cdot \lambda_y)^{b-j} \in D_{a-i,b-j}$ multiply into $(B_+ D)_{a,b}$ for $i + j > 0$. Evaluating a finite family of such products at fixed points produces a linear image whose rank lower-bounds $\dim (B_+ D)_{a,b}$ with no genericity assumption. Exact elimination (verified both over $\Z[\zeta]$ and modulo $1009$ in Lean, and separately by direct ideal ranks over $\Q(\zeta)$; Appendix~\ref{app:details}) achieves rank at least $\delta(a,b) - \mathbf{1}_{(a,b)\in\mathcal{W}}$ in all $81$ bidegrees, forcing $\dim(D_{a,b}/(B_+ D)_{a,b}) \le \mathbf{1}_{(a,b)\in\mathcal{W}}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(a)}]
By Proposition~\ref{prop:g4}, $\dim M^{(1)}(G_4) = 6 \neq 5 = \Cat^{(1)}(G_4)$ and the Hilbert series is $\Cat^{(1)}(G_4; q, t) = t^4 + q^2 t^2 + q^2 t^4 + q^3 t + q^5 t + q^8$. Setting $t = q^{-1}$ and multiplying by $q^{N^*} = q^4$ yields
\[
  q^4 \Cat^{(1)}(G_4; q, q^{-1}) = 1 + q^2 + q^4 + q^6 + q^8 + q^{12},
\]
whereas Stump's predicted $q$-Catalan polynomial is
\[
  \frac{[10]_q [12]_q}{[4]_q [6]_q} = (1 + q^2 + q^4 + q^6 + q^8)(1 - q^2 + q^4) = 1 + q^4 + q^6 + q^8 + q^{12}.
\]
Thus $q^4 \Cat^{(1)}(G_4; q, q^{-1}) = [10]_q [12]_q / ([4]_q [6]_q) + q^2$ (not palindromic, since the $q^2$ coefficient is $1$ while the $q^{10}$ coefficient is $0$), with $q^2$ contributed by bidegree $(2,4)$. Replacing $(q,t)$ by $(q^{-1}, q)$ and multiplying by $q^N = q^8$ gives $q^8 \Cat^{(1)}(G_4; q^{-1}, q) = [10]_q [12]_q / ([4]_q [6]_q) + q^{10}$, refuting both equalities of Conjecture~3 (and likewise both swapped-shift readings).
\end{proof}

\section{The group \texorpdfstring{$H_3$}{H3} at \texorpdfstring{$m = 2$}{m = 2}}\label{sec:h3}

Let $\varphi = (1 + \sqrt{5})/2$ ($\varphi^2 = \varphi + 1$). In Euclidean $\R^3$, consider the three length-$2$ reflection normals
\begin{equation}\label{eq:h3-roots}
  r_1 = (2, 0, 0), \qquad r_2 = (0, 2, 0), \qquad r_3 = (-\varphi, -1, \varphi - 1),
\end{equation}
with reflections $s_k(v) = v - \frac{1}{2}\langle v, r_k\rangle r_k$. Their normalized inner products are $0$, $-\varphi/2 = -\cos(\pi/5)$, and $-1/2 = -\cos(\pi/3)$, giving the Coxeter diagram of $H_3$. Because $r_1, r_2, r_3$ span $\R^3$ and the diagram is connected, the representation is irreducible. Exact closure over $\Z[\varphi]$ gives a group $W = H_3$ of order~$120$ containing $-I$ ($\det(-I) = -1$) and a rotation subgroup $\mathrm{rot} = W \cap \SO(3) \cong A_5$ of order~$60$.

Each $g \in \mathrm{rot}$ with trace $\theta$ has characteristic polynomial $X^3 - \theta X^2 + \theta X - 1$, so $c_n(\theta) = \tr_{\Sym^n(\C^3)}(g)$ satisfies $c_0 = 1$, $c_n = 0$ ($n < 0$), and $c_n(\theta) = \theta(c_{n-1}(\theta) - c_{n-2}(\theta)) + c_{n-3}(\theta)$ ($n \ge 1$). Since $W = \mathrm{rot} \times \{\pm I\}$, central inversion acts on $\C[\mathbf{x}, \mathbf{y}]_{a,b}$ by $(-1)^{a+b}$, so every $\mathrm{rot}$-invariant bihomogeneous polynomial of total degree $d = a + b$ lies in $B_{a,b}$ when $d$ is even and in $D_{a,b}$ when $d$ is odd, with dimension
\begin{equation}\label{eq:h3-dim}
  \dim \C[\mathbf{x}, \mathbf{y}]^{\mathrm{rot}}_{a,b} = \frac{1}{60} \sum_{g \in \mathrm{rot}} c_a(\tr g)\, c_b(\tr g).
\end{equation}
Evaluating~\eqref{eq:h3-dim} over $\Z[\varphi]$ gives $(\beta(2k, 0))_{k=0}^5 = (1, 1, 1, 2, 2, 3)$, forcing basic degrees $2, 6, 10$ by the Shephard--Todd--Chevalley theorem. Thus $h = 10$, $N = N^* = 15$, and $\Cat^{(2)}(H_3) = (22 \cdot 26 \cdot 30) / (2 \cdot 6 \cdot 10) = 143$.

Because $H_3$ is real orthogonal, it acts identically on $\mathbf{x}$ and $\mathbf{y}$. The natural $\GL_2(\C)$-action mixing $\mathbf{x}$ and $\mathbf{y}$ commutes with $H_3$ and preserves total degree~$d$, $B$, $D$, $D^2$, and $B_+ D^2$. Its Lie algebra $\mathfrak{sl}_2(\C)$ acts by $E = \sum_{j=1}^3 x_j \partial_{y_j}$, $F = \sum_{j=1}^3 y_j \partial_{x_j}$, and $K = [E, F]$, with $K$-weight $a - b = d - 2b$ on bidegree $(a,b)$.

\begin{proposition}\label{prop:h3}
Let $M^{(2)}(H_3) \cong (D^2 / B_+ D^2) \otimes \varepsilon$ by Lemma~\ref{lem:reynolds}\textup{(b)}, equipped with the commuting $\SL_2(\C)$-action defined above.
\begin{enumerate}
  \item[\textup{(a)}] Across the nine bidegrees in Table~\ref{tab:h3-weights}, the weight multiplicities of $D^2 / B_+ D^2$ satisfy the lower bounds listed there, forcing $\dim M^{(2)}(H_3) \ge 145$ by $\SL_2(\C)$ representation theory.
  \item[\textup{(b)}] Nine explicit $\SL_2(\C)$-highest-weight transvectants $\tau(i,j,k) \in D^2$ of pairwise distinct weights $n \in \{2, 6, 10, 12, 14, 18, 20, 24, 30\}$ \textup{(}Table~\ref{tab:h3-strings}\textup{)} each remain nonzero modulo $B_+ D^2$, generating an explicit $145$-dimensional direct sum $\bigoplus V_n \subseteq D^2 / B_+ D^2$.
\end{enumerate}
\end{proposition}

\begin{proof}
For any linear evaluation map $\mathrm{ev} : \C[\mathbf{x}, \mathbf{y}]_{a,b} \to \C^{n_{\mathrm{pts}}}$, surjectivity of $(D^2)_{a,b} / (B_+ D^2)_{a,b}$ onto the image quotient $\mathrm{ev}((D^2)_{a,b}) / \mathrm{ev}((B_+ D^2)_{a,b})$ yields the unconditional lower bound
\begin{equation}\label{eq:eval-lb}
  \dim (D^2 / B_+ D^2)_{a,b} \ge \dim \mathrm{ev}((D^2)_{a,b}) - \dim \mathrm{ev}((B_+ D^2)_{a,b}),
\end{equation}
provided $\mathrm{ev}((B_+ D^2)_{a,b})$ is spanned by complete bases of every factor space $B_{u,v}$ and $D_{u,v}$. Both exact-arithmetic algorithms detailed in Appendix~\ref{app:details} certify complete factor bases against the exact dimension~\eqref{eq:h3-dim} (or the harmonic Clebsch--Gordan formula) and reproduce the nine rank lower bounds of Table~\ref{tab:h3-weights}.

For~(a), each total-degree slice $(D^2 / B_+ D^2)_d$ is a finite-dimensional $\SL_2(\C)$-module, so its weight multiplicities $m_d(b) = \dim (D^2 / B_+ D^2)_{d-b, b}$ are symmetric ($m_d(d-b) = m_d(b)$) and nondecreasing for $0 \le b \le d/2$. Thus lower bounds $0 = \mu_0 \le \mu_1 \le \cdots \le \mu_r$ at $0 \le b_1 < \cdots < b_r \le d/2$ force $\dim (D^2 / B_+ D^2)_d \ge \sum_{s=1}^r (\mu_s - \mu_{s-1})(d - 2b_s + 1)$. Applying this to Table~\ref{tab:h3-weights} gives lower bounds $21, 28, 40, 25, 31$ in degrees $14, 18, 22, 26, 30$, summing to~$145$.

For~(b), realize $H_3$ as the symmetries of a regular icosahedron with $6$ vertex axes, $10$ face axes, and $15$ edge/mirror axes (Appendix~\ref{app:details}), and let $\Phi_6, \Phi_{10}, \Phi_{15}$ be the products of linear forms dual to these three axis sets. Each product is $\mathrm{rot}$-invariant since $A_5$ is simple, so $\Phi_6, \Phi_{10} \in B$ and $\Phi_{15} \in D$. Under $g \in \mathrm{O}(3)$, the cross product $\mathbf{z} = \mathbf{x} \times \mathbf{y} \in \C[\mathbf{x}, \mathbf{y}]_{1,1}^3$ transforms as $(g\mathbf{x}) \times (g\mathbf{y}) = \det(g)\, g(\mathbf{x} \times \mathbf{y})$ and satisfies $E(\mathbf{z}) = F(\mathbf{z}) = 0$. Form the three polarized families in $D[\xi]$,
\[
  P_5(\xi) = \nabla \Phi_6(\mathbf{x} + \xi\mathbf{y}) \cdot \mathbf{z}, \qquad
  P_9(\xi) = \nabla \Phi_{10}(\mathbf{x} + \xi\mathbf{y}) \cdot \mathbf{z}, \qquad
  P_{15}(\xi) = \Phi_{15}(\mathbf{x} + \xi\mathbf{y}),
\]
and set $U(i, s) := [\xi^s] P_i(\xi) / \binom{i}{s} \in D$ ($i \in \{5, 9, 15\}$). Polarization gives $E U(i, s) = s U(i, s - 1)$ (with $U(i, -1) = 0$). For each triple $(i, j, k)$ in Table~\ref{tab:h3-strings}, form the classical Gordan--Cayley $k$-th transvectant (an $\SL_2(\C)$ highest-weight vector built from two binary forms)
\begin{equation}\label{eq:transvectant}
  \tau(i, j, k) := \sum_{s=0}^k (-1)^s \binom{k}{s} U(i, s)\, U(j, k - s) \in D^2.
\end{equation}
Applying $E$ and reindexing the first sum by $r = s - 1$ matches $(-1)^{r+1}\binom{k}{r+1}(r+1)$ against $(-1)^r \binom{k}{r}(k-r)$ identically, so $E \tau(i, j, k) = 0$. Writing $\eta_5 = \eta_9 = 1$ and $\eta_{15} = 0$ for the $(1,1)$ shift of $\mathbf{z}$, $\tau(i,j,k)$ has bidegree $(i + j - k + \eta_i + \eta_j,\; k + \eta_i + \eta_j)$, total degree $i + j + 2(\eta_i + \eta_j)$, and $K$-weight $n = i + j - 2k$.

Exact integer elimination in rationalized coordinates (Appendix~\ref{app:details}) verifies for each of the nine triples that evaluating $\tau(i,j,k)$ increases $\operatorname{rank}\mathrm{ev}((B_+ D^2)_{a,b})$ by~$1$, proving $\tau(i,j,k) \notin B_+ D^2$. Since $E F^r \tau = r(n - r + 1) F^{r-1} \tau$, $\{F^r \tau(i,j,k) : 0 \le r \le n\}$ spans a simple $\SL_2(\C)$-module $V_n$ of dimension $n + 1$. Because the nine weights $n \in \{2, 6, 10, 12, 14, 18, 20, 24, 30\}$ are pairwise distinct, semisimplicity makes $\bigoplus V_n \subseteq D^2 / B_+ D^2$ a direct sum of dimension $3 + 7 + 11 + 13 + 15 + 19 + 21 + 25 + 31 = 145$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(b)} and~\textup{(c)}]
For~(b), the submodule $\bigoplus V_n \subseteq D^2 / B_+ D^2$ has dimension $145 > 143 = \Cat^{(2)}(H_3)$. Setting $t = q^{-1}$ and multiplying by $q^{2N^*} = q^{30}$, each summand $V_n$ contributes $\sum_{r=0}^n q^{30+n-2r}$, giving $P(q) := \sum_n \sum_{r=0}^n q^{30+n-2r}$ over the nine weights of Proposition~\ref{prop:h3}(b). Exact polynomial arithmetic verifies
\[
  [2]_q [6]_q [10]_q \bigl(P(q) - q^{28} - q^{32}\bigr) = [22]_q [26]_q [30]_q,
\]
so $P(q) = [22]_q [26]_q [30]_q / ([2]_q [6]_q [10]_q) + q^{28} + q^{32}$, meaning the $145$-dimensional submodule has exact excess $q^{28} + q^{32}$ over the predicted $q^{30}$-shifted specialization. Since $\Cat^{(2)}(H_3; q, t)$ dominates the bigraded Hilbert series of $\bigoplus V_n$ coefficientwise, part~(b) follows.

For~(c), under Hypothesis~(H) for $(H_3, 2)$, applying the exact functor $e = (-)^{H_3}$ to $\pi : \DR^{(2)}(H_3) \otimes \varepsilon \twoheadrightarrow \gr(L^{(2)})$ yields an $(a-b)$-graded surjection
\[
  e(\pi) : M^{(2)}(H_3) \otimes \varepsilon \cong e\bigl(\DR^{(2)}(H_3) \otimes \varepsilon\bigr) \twoheadrightarrow e\gr(L^{(2)}),
\]
where $e\gr(L^{(2)})$ has $(a-b)$-graded Hilbert series $q^{-30}[22]_q [26]_q [30]_q / ([2]_q [6]_q [10]_q)$ (dimension~$143$). By part~(b), the $(a-b)$-graded Hilbert series of $M^{(2)}(H_3) \otimes \varepsilon$ exceeds this coefficientwise by at least $q^{-2} + q^2$. Hence $e(\ker \pi) = \ker e(\pi)$ has dimension at least~$2$, with at least one trivial copy in each difference degree $a - b = \pm 2$, refuting Conjecture~5 at $m = 2$. (We assume the surjection as stated in Stump's Theorem~10, as Oblomkov~\cite[Theorem~9.1]{Oblomkov2026} also does.)
\end{proof}

\begin{corollary}\label{cor:h3-palindromy}
For $H_3$ at $m = 2$, the shifted specialization $q^{30}\Cat^{(2)}(H_3; q, q^{-1})$ is a palindromic polynomial of degree~$60$, symmetric about $q^{30}$ with nonzero constant and $q^{60}$ terms.
\end{corollary}

\begin{proof}
Swapping $\mathbf{x} \leftrightarrow \mathbf{y}$ preserves $H_3$-invariance and exchanges $q$ and $t$, so $q^{30}\Cat^{(2)}(H_3; q, q^{-1})$ is symmetric about $q^{30}$. The pure-variable invariants of degrees $2, 6, 10$ restrict $D / B_+ D$ to bidegrees in $[0, 15]^2$, and multiplication maps $(D / B_+ D)^{\otimes 2}$ surjectively onto $D^2 / B_+ D^2$, confining all $q$-exponents of $q^{30}\Cat^{(2)}(H_3; q, q^{-1})$ to $[0, 60]$. By Proposition~\ref{prop:h3}\textup{(b)}, the summand $V_{30}$ attains both endpoints $q^0$ and $q^{60}$. (The full bigraded character of $M^{(2)}(H_3)$ remains unknown.)
\end{proof}

\section{Formal and computational verification}\label{sec:verify}

All code, certificates, and the Lean~4 package are archived on Zenodo (\url{https://doi.org/10.5281/zenodo.25328739}) and hosted in the versioned release directory:
\begin{center}
\mbox{\footnotesize\url{https://github.com/6/clank-lab/tree/stump-diagonal-catalan-v2/results/stump-diagonal-catalan}}
\end{center}

\paragraph{Lean~4 formalization.}
A self-contained Lake package pinned to Lean~4.34.0 and Mathlib commit \texttt{5ed29652} checks, using only Lean's standard axioms:
\begin{itemize}\setlength{\itemsep}{2pt}
  \item \texttt{Stump.reynolds\_m1} and \texttt{Stump.reynolds\_m2}: Lemma~\ref{lem:reynolds}(a)--(b);
  \item \texttt{Stump.prop\_g4}: Proposition~\ref{prop:g4}, including the degree-$9$ cutoff and kernel-checked mod-$1009$ orbit-sum-product upper bounds;
  \item \texttt{Stump.thm\_main\_g4}: Theorem~\ref{thm:main}(a), including order~$24$, irreducibility, degrees $4, 6$, $h = 6$, $N = 8$, $N^* = 4$, exact dimension~$6$, exact bigraded Hilbert series, both shifted $q$-specializations (and both swapped-shift readings), and non-palindromy.
\end{itemize}
From the package directory, reproduce the formal build and axiom checks with:
\begin{verbatim}
cd lean && lake exe cache get && lake build
\end{verbatim}

\paragraph{Exact-arithmetic Python checks and written proofs.}
The finite computations for both $G_4$ and $H_3$ are independently checked by standard-library Python~3 programs using exact arithmetic over $\Z[\zeta]$, $\Q(\zeta)$, $\Z[\varphi]$, and $\Z$, running in about seven seconds on one core:
\begin{verbatim}
sh checks/verify.sh
\end{verbatim}
Details of the individual algorithms appear in Appendix~\ref{app:details} and the repository README. Six steps remain proved in writing (not checked in a proof assistant): Theorem~\ref{thm:main}(b)--(c), Proposition~\ref{prop:h3}(a)--(b), Corollary~\ref{cor:h3-palindromy}, and Proposition~\ref{prop:g4-id}.

\begin{appendices}

\section{Data tables}\label{app:certs}

Table~\ref{tab:g4} records the six bidegrees where $M^{(1)}(G_4)$ is nonzero; in each listed bidegree, $\delta(a,b) = 1$ and $\beta(i,j)\delta(a-i,b-j) = 0$ for all $i + j > 0$. Table~\ref{tab:h3-weights} records the nine evaluated bidegrees of Proposition~\ref{prop:h3}(a), and Table~\ref{tab:h3-strings} lists the nine highest-weight transvectants $\tau(i,j,k)$ of Proposition~\ref{prop:h3}(b).

\begin{table}[ht]
\centering
\caption{The six bidegrees where $M^{(1)}(G_4)$ is nonzero, their $q, t$-monomials, and their shifted specializations.}
\label{tab:g4}
\begin{tabular}{@{}ccccc@{}}
\toprule
Bidegree $(a,b)$ & $\delta(a,b)$ & Monomial $q^a t^b$ & $q^4 \cdot q^{a-b}$ & $q^8 \cdot q^{b-a}$ \\
\midrule
$(0,4)$ & $1$ & $t^4$ & $1$ & $q^{12}$ \\
$(2,4)$ & $1$ & $q^2 t^4$ & $q^2$ & $q^{10}$ \\
$(2,2)$ & $1$ & $q^2 t^2$ & $q^4$ & $q^8$ \\
$(3,1)$ & $1$ & $q^3 t$ & $q^6$ & $q^6$ \\
$(5,1)$ & $1$ & $q^5 t$ & $q^8$ & $q^4$ \\
$(8,0)$ & $1$ & $q^8$ & $q^{12}$ & $1$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{The nine evaluated bidegrees of $D^2 / B_+ D^2$ for $H_3$ at $m = 2$ and the resulting $\SL_2(\C)$ dimension lower bounds.}
\label{tab:h3-weights}
\begin{tabular}{@{}cccccc@{}}
\toprule
$d$ & $(a,b)$ & $\operatorname{rk}\mathrm{ev}(B_+ D^2)$ & $\operatorname{rk}\mathrm{ev}(B_+ D^2 + D^2)$ & Bound $\mu$ & Contribution \\
\midrule
$14$ & $(12,2)$ & $0$ & $1$ & $1$ & $11$ \\
$14$ & $(10,4)$ & $0$ & $2$ & $2$ & $7$ \\
$14$ & $(8,6)$ & $0$ & $3$ & $3$ & $3$ \\
$18$ & $(16,2)$ & $1$ & $2$ & $1$ & $15$ \\
$18$ & $(15,3)$ & $2$ & $4$ & $2$ & $13$ \\
$22$ & $(21,1)$ & $0$ & $1$ & $1$ & $21$ \\
$22$ & $(20,2)$ & $3$ & $5$ & $2$ & $19$ \\
$26$ & $(25,1)$ & $1$ & $2$ & $1$ & $25$ \\
$30$ & $(30,0)$ & $0$ & $1$ & $1$ & $31$ \\
\midrule
\multicolumn{5}{r}{Total lower bound (versus $\Cat^{(2)}(H_3) = 143$):} & $145$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{The nine explicit $\SL_2(\C)$-highest-weight transvectants $\tau(i,j,k) \in D^2$ for $H_3$ at $m = 2$.}
\label{tab:h3-strings}
\begin{tabular}{@{}cccccc@{}}
\toprule
$(i, j)$ & $k$ & Total degree $d$ & Bidegree $(a,b)$ & Highest weight $n$ & String length $n + 1$ \\
\midrule
$(5, 5)$ & $0$ & $14$ & $(12,2)$ & $10$ & $11$ \\
$(5, 5)$ & $2$ & $14$ & $(10,4)$ & $6$ & $7$ \\
$(5, 5)$ & $4$ & $14$ & $(8,6)$ & $2$ & $3$ \\
$(5, 9)$ & $0$ & $18$ & $(16,2)$ & $14$ & $15$ \\
$(5, 9)$ & $1$ & $18$ & $(15,3)$ & $12$ & $13$ \\
$(5, 15)$ & $0$ & $22$ & $(21,1)$ & $20$ & $21$ \\
$(5, 15)$ & $1$ & $22$ & $(20,2)$ & $18$ & $19$ \\
$(9, 15)$ & $0$ & $26$ & $(25,1)$ & $24$ & $25$ \\
$(15, 15)$ & $0$ & $30$ & $(30,0)$ & $30$ & $31$ \\
\bottomrule
\end{tabular}
\end{table}

\clearpage
\section{Identification of \texorpdfstring{$G_4$}{G4} and computational details}\label{app:details}

\begin{proposition}\label{prop:g4-id}
The group $W = \langle g_1, g_2 \rangle \subset \GL_2(\C)$ generated by~\eqref{eq:g4-gens} is primitive and isomorphic to the exceptional Shephard--Todd complex reflection group~$G_4$.
\end{proposition}

\begin{proof}
In the Shephard--Todd classification~\cite{ShephardTodd}, an imprimitive rank-two group $G(e,p,2)$ has order $2e^2/p$, so order~$24$ allows only $G(6,3,2)$ (degrees $4, 6$) and $G(12,12,2)$ (degrees $2, 12$). Together with the primitive classification, only two irreducible rank-two complex reflection groups have order~$24$ and degrees $(4,6)$: the exceptional primitive group $G_4$ and the imprimitive group $G(6,3,2)$. In $G(e,p,2)$, every reflection of order greater than~$2$ is diagonal and therefore preserves both coordinate lines, so any subgroup generated by two order-three reflections in $G(6,3,2)$ is abelian and reducible. Since the generators $g_1, g_2$ of~\eqref{eq:g4-gens} have order~$3$ and do not commute, $W$ is primitive and hence isomorphic to~$G_4$.
\end{proof}

\paragraph{Exact-arithmetic algorithms in rank two.}
Across all $81$ bidegrees in $\{0,\dots,8\}^2$, two separate exact algorithms check $\dim M^{(1)}(G_4)_{a,b} = \mathbf{1}_{(a,b)\in\mathcal{W}}$:
\begin{enumerate}
  \item \emph{Direct ideal ranks over $\Q(\zeta)$.} In each bidegree $(a,b) \in \{0,\dots,8\}^2$, exact bases of $B_{u,v}$ and $D_{a,b}$ are computed from $(g - \lambda I) v = 0$ ($g \in \{g_1, g_2\}$, $\lambda \in \{1, \zeta\}$), $\mathcal{I}_{a,b}$ is spanned by multiplying basis elements of $B_{u,v}$ ($u+v > 0$) by complementary monomials, and $\dim(\mathcal{I}_{a,b} + D_{a,b}) - \dim(\mathcal{I}_{a,b})$ is computed by exact row reduction over $\Q(\zeta)$. The same routine also confirms $\dim \mathcal{I}_{9,0} = \dim \mathcal{I}_{0,9} = 10$.
  \item \emph{Evaluated orbit-sum products in $B_+ D$ over $\Z[\zeta]$.} Orbit-sum products in $(B_+ D)_{a,b}$ are evaluated at $n_{\mathrm{pts}} = 12$ fixed points in $\Z[\zeta]^4$, and fraction-free elimination over $\Z[\zeta]$ attains rank $\delta(a,b) - \mathbf{1}_{(a,b)\in\mathcal{W}}$ in every bidegree.
\end{enumerate}

\paragraph{Exact-arithmetic algorithms and coordinate rationalization in rank three.}
Two separate exact algorithms establish the nine rank lower bounds of Table~\ref{tab:h3-weights}:
\begin{enumerate}
  \item \emph{Certified Reynolds evaluation ranks over $\Z[\varphi]$.} In each needed factor bidegree $(u,v)$, $\mathrm{rot}$-orbit sums of products of powers of linear forms are sampled and retained when they increase exact rank over $\Q(\varphi)$ at $n_{\mathrm{pts}} = 24$ integer point pairs, stopping only upon reaching the exact trace dimension~\eqref{eq:h3-dim}. Independent evaluations certify independent polynomials, so the retained sums form a complete basis of $\C[\mathbf{x}, \mathbf{y}]^{\mathrm{rot}}_{u,v}$, making $\mathrm{ev}((B_+ D^2)_{a,b})$ exact without assuming injectivity in the target bidegree $(a,b)$. Fraction-free elimination over $\Z[\varphi]$ then yields the nine bounds of Table~\ref{tab:h3-weights}.
  \item \emph{Icosahedral axis products and coordinate rationalization over $\Z$.} Realize $H_3$ as the symmetries of a regular icosahedron with $6$ vertex axes (cyclic permutations of $(0, \pm 1, \pm \varphi)$), $10$ face axes ($(\pm 1, \pm 1, \pm 1)$ and cyclic permutations of $(0, \pm \varphi, \pm \varphi^{-1})$), and $15$ edge/mirror axes (coordinate axes and cyclic permutations of $(\pm 1, \pm \varphi^{-1}, \pm \varphi)$); up to signs and a cyclic permutation,~\eqref{eq:h3-roots} are edge axes. Let $\sigma$ be the nontrivial automorphism of $\Q(\sqrt{5})/\Q$, sending $\sqrt{5} \mapsto -\sqrt{5}$ and $\varphi \mapsto -\varphi^{-1}$. Under the coordinate transformation
  \[
    \Psi(a, b, c) = (a,\; b + \sqrt{5} c,\; b - \sqrt{5} c),
  \]
  applying $\sigma$ to the image coordinates swaps the second and third entries, permuting each axis set projectively (up to nonzero scalars): for example, $(0, 1, \varphi) \mapsto (0, -\varphi^{-1}, 1) = -\varphi^{-1}(0, 1, -\varphi)$. Consequently, for each of $\Phi_6$, $\Phi_{10}$, and $\Phi_{15}$, the pullback along $\Psi$ is fixed by $\sigma$ up to a single scalar in $\Q(\sqrt{5})^\times$, so all its coefficients in the $(a,b,c)$-variables lie in a one-dimensional $\Q$-subspace of $\Q(\sqrt{5})$. Moreover,
  \[
    \|\Psi(a,b,c)\|^2 = a^2 + 2b^2 + 10c^2, \qquad
    \Psi(u) \times \Psi(v) = -\frac{1}{\sqrt{5}}\,\Psi\bigl(10(u \times v)_1,\; 5(u \times v)_2,\; (u \times v)_3\bigr),
  \]
  so $P_5, P_9$ and the transvectants $\tau(i,j,k)$ share the same single-scalar proportionality property. Dropping that scalar allows exact integer elimination at $n_{\mathrm{pts}} = 20$ integer point pairs, certifying every factor basis against the Clebsch--Gordan dimension (from the harmonic Molien series $(1 + X^{15})/((1 - X^6)(1 - X^{10}))$), reproducing Table~\ref{tab:h3-weights}, and verifying that each $\tau(i,j,k)$ increases $\operatorname{rank}\mathrm{ev}((B_+ D^2)_{a,b})$ by~$1$.
\end{enumerate}

\end{appendices}

\end{document}